\documentclass[11pt]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Exact first returns and excursions of the elephant random walk in the critical window},
  pdfauthor={Yiheng Fang}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Reals}{\mathbb R}
\newcommand{\Integers}{\mathbb Z}
\newcommand{\Law}{\mathcal L}
\newcommand{\Cspace}{C[0,1]}
\newcommand{\BL}{d_{\mathrm{BL}}}
\newcommand{\exc}{\mathbf e}
\newcommand{\eqd}{\mathrel{\stackrel{\mathrm d}{=}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\bridge}{\mathcal B}
\newcommand{\Filtration}{\mathcal F}
\newcommand{\Forward}{\mathsf U}
\newcommand{\Backward}{\mathsf V}
\allowdisplaybreaks[1]

\title{Exact first returns and excursions of the elephant random walk in the critical window}
\author{Yiheng Fang\thanks{New York University. ORCID: 0009-0002-0607-1355.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the first return to zero of the elephant random walk started
with a positive step. For even $N$ and memory coefficient
$a=1/2+\lambda/(2\log N)$, the probability of a first return at $N$
is asymptotic to
\[
 \frac{2\sqrt{2}}{\pi}\,
 \frac{e^{-\lambda}}{N(\log N)^{3/2}}
 \left(\int_0^1 e^{-\lambda v}\,dv\right)^{-3/2}.
\]
Conditionally on this return, the walk observed on logarithmic time
and divided at step $j$ by $\sqrt{j\log N}$ converges to a deterministically
rescaled and time-changed Brownian excursion. Both limits hold locally
uniformly in $\lambda$. We split the excursion at an intermediate time
and transform the two pieces into chains run in opposite directions.
Each chain has a three-dimensional Bessel limit. Log-concavity of the
killed transition probabilities gives the lattice estimates needed to
multiply their distributions at the split and to control small heights.
\end{abstract}

\section{Introduction and main result}\label{sec:intro}

The elephant random walk chooses a previous increment uniformly and
repeats it with probability $p$, reversing it otherwise
\cite{schutzTrimper}. After $k$ steps the numbers of positive and
negative increments are $(k+S_k)/2$ and $(k-S_k)/2$. Thus the position
is a time-inhomogeneous Markov chain with conditional drift $aS_k/k$,
where $a=2p-1$. The critical value $p=3/4$ separates the diffusive and
superdiffusive regimes \cite{baurBertoin}.

At criticality the first return time $\tau$ has a slowly varying tail.
By Fang \cite[Theorem~1.2]{fang},
\begin{equation}\label{eq:tail}
 \PP(\tau>n)\sim \frac{2\sqrt{2}}{\pi\sqrt{\log n}}.
\end{equation}
Symmetry gives the same tail for either choice of the first step.
For even $N$ the mass at $N$ is the difference of the tails at $N-2$
and $N$. The expected order of this difference is smaller than the
tail by a factor of order $N\log N$, so the equivalent
\eqref{eq:tail} alone does not determine it. We compute this mass and
the law of the whole excursion in a window in which the accumulated
effect of the change in drift is of order one.

\subsection{The walk and the scaling}
Throughout, $N$ tends to infinity through even integers. For $\lambda\in\Reals$ put
\[
 L=\log N,\qquad a=a_N(\lambda)=\frac12+\frac{\lambda}{2L},
 \qquad t_j=\frac{\log j}{L}\quad (1\le j\le N).
\]
Under $\PP_{N,\lambda}$ we take $S_0=0$, $S_1=1$ and, with
$\Filtration_k=\sigma(S_0,\ldots,S_k)$, prescribe
\begin{equation}\label{eq:kernel}
 \PP_{N,\lambda}(S_{k+1}=S_k+\delta\mid\Filtration_k)
 = P_k(S_k,S_k+\delta)
 = \frac{1+\delta a S_k/k}{2},\qquad \delta\in\{-1,1\}.
\end{equation}
The same $a$ is used at every step of a given walk. On each compact
parameter set we take $N$ large enough that $2/5\le a\le3/5$.
Section~\ref{sec:markov} shows why conditioning on the whole past in
\eqref{eq:kernel} matters.

Define $\tau=\inf\{k\ge2:S_k=0\}$, with $\inf\varnothing=\infty$.
The path alternating between $1$ and $2$ up to time $N-1$ and then
stepping to $0$ has positive probability. In particular the conditional
law given $\tau=N$ exists. Let $W_N\in\Cspace$ be linear between the
vertices
\[
 W_N(t_j)=\frac{S_j}{\sqrt{jL}},\qquad 1\le j\le N.
\]
We equip $\Cspace$ with the supremum norm and write $\BL$ for the
bounded Lipschitz distance, using test functions bounded in absolute
value by one with Lipschitz constant at most one.

Let $\exc$ be a standard Brownian excursion of duration one, with
underlying Brownian motion of variance one per unit time. Write
\begin{align}
 G_\lambda(t)&=\int_0^t e^{-\lambda v}\,dv,\qquad
 T_\lambda=G_\lambda(1),\qquad
 \kappa(\lambda)=\frac{2\sqrt{2}}{\pi}e^{-\lambda}T_\lambda^{-3/2},
 \label{eq:targets}\\
 \mathcal E_\lambda(t)&=
 e^{\lambda t/2}\sqrt{T_\lambda}\,
 \exc\bigl(G_\lambda(t)/T_\lambda\bigr),\qquad 0\le t\le1.
 \label{eq:targetpath}
\end{align}

\begin{theorem}\label{thm:main}
For the walk \eqref{eq:kernel} and every compact $K\subset\Reals$,
\begin{align}
 \sup_{\lambda\in K}
 \left|NL^{3/2}\PP_{N,\lambda}(\tau=N)-\kappa(\lambda)\right|
 &\longrightarrow 0,\label{eq:mainlocal}\\
 \sup_{\lambda\in K}
 \BL\bigl(\Law_{N,\lambda}(W_N\mid\tau=N),\Law(\mathcal E_\lambda)\bigr)
 &\longrightarrow 0.\label{eq:mainpath}
\end{align}
\end{theorem}

In particular, at $p=3/4$ one has
\[
 \PP(\tau=2n)\sim\frac{\sqrt{2}}{\pi n(\log(2n))^{3/2}},
 \qquad \Law(W_{2n}\mid\tau=2n)\Longrightarrow\Law(\exc).
\]
At equal distances from criticality, the limiting excursion laws on
the two sides of the window coincide. The return constants satisfy a
simple ratio formula. Specifically,
\begin{equation}\label{eq:symmetry}
 \mathcal E_{-\lambda}\eqd\mathcal E_\lambda,\qquad
 \frac{\kappa(\lambda)}{\kappa(-\lambda)}=e^{-\lambda/2}.
\end{equation}
Indeed, by the radial bridge representation recalled in
Section~\ref{sec:excursion}, $\mathcal E_\lambda$ is the norm of three
independent copies of a centered Gaussian process. For $0\le t\le r\le1$
and $\lambda\ne0$ its covariance is
\[
 e^{\lambda(t+r)/2}G_\lambda(t)
 \frac{T_\lambda-G_\lambda(r)}{T_\lambda}
 =\frac{2\sinh(\lambda t/2)\sinh(\lambda(1-r)/2)}
        {\lambda\sinh(\lambda/2)}.
\]
This is even in $\lambda$, with limit $t(1-r)$ at zero. The second
identity in \eqref{eq:symmetry} follows from $T_{-\lambda}=e^\lambda T_\lambda$.

\subsection{Related results and proof strategy}
Bertoin \cite{bertoin} obtained first-return tail estimates in the
diffusive regime. For the walk conditioned to avoid zero indefinitely,
Iba and Tokumitsu \cite[Theorems~1.4 and~1.9]{ibaTokumitsu} identified
the transition kernel for $0<p\le3/4$ and proved, at $p=3/4$, a
three-dimensional Bessel limit on positive logarithmic times.
Their kernel on the positive half-line is the forward transform used
below. We need convergence down to logarithmic time zero with a
parameter varying on both sides of $3/4$, as well as a corresponding
limit running backwards from the last positive step.

For walks with independent identically distributed increments,
Caravenna and Chaumont \cite{caravennaChaumont} used local estimates
and absolute continuity to prove an invariance principle for positive
bridges. Here the transition kernels depend on time and height.
Even the local limit estimates for the unrestricted elephant walk
\cite{muraharaTokumitsu} concern a different distribution from the
one obtained by killing at zero.

Our argument uses the scale $j^a\sqrt L$. It removes the linear part
of the drift to first order, and the sum of the squared inverse scales
up to $N^t$ approximates $G_\lambda(t)$. At a split time
$m=\lfloor N^\theta\rfloor$, $0<\theta<1$, the two changes of measure
in Section~\ref{sec:transforms} introduce a factor $x^{-2}$ at the
common height $x$. Weak convergence of the two chains in
Section~\ref{sec:bessel} leaves two issues at the split. The heights
must agree at a single lattice site, and the rescaled weight is
singular at zero. Section~\ref{sec:local} resolves both issues by
log-concavity. The resulting product of two local profiles gives the
return mass in Section~\ref{sec:mass} and the change of measure to a
radial Brownian bridge in Section~\ref{sec:paths}. The backward chain
also supplies tightness at the returning endpoint.

\subsection{Sequential notation}
Fix an arbitrary sequence $\lambda=\lambda_N\to\ell$ in a compact
set $K$. We suppress the parameters on probabilities and expectations,
and set
\begin{equation}\label{eq:scales}
 G=G_\ell,\qquad T=G(1),\qquad d_j=j^a\sqrt L,\qquad
 Z_N(t_j)=S_j/d_j.
\end{equation}
Again we use linear interpolation. Uniformly for $1\le j\le N$,
\begin{equation}\label{eq:c}
 c_j:=d_j^{-2}=\frac{e^{-\lambda_N t_j}}{jL}\asymp\frac1{jL}.
\end{equation}
In what follows $m=\lfloor N^\theta\rfloor$ for a fixed
$\theta\in(0,1)$. Constants $c,C>0$ may depend on $K$ and $\theta$
and may change from line to line. We pass from convergent parameter
sequences to compact uniformity in Section~\ref{sec:excursion}.

\section{Two changes of measure}\label{sec:transforms}

For $1\le j\le N$ define the positive state space
\[
 E_j=\{x\in\Integers:1\le x\le j,\ x\equiv j\pmod 2\},
\]
and for $j<N$ and $x\in E_j$ let
\begin{align*}
 p_j(x)&=\PP(\tau>j,S_j=x),\\
 b_j(x)&=\PP_{j,x}(S_i>0\text{ for }j\le i<N,\ S_{N-1}=1),
\end{align*}
where $\PP_{j,x}$ starts the chain at $(j,x)$. Extend both arrays by
zero off $E_j$. The last step has probability
$\rho=P_{N-1}(1,0)=(1-a/(N-1))/2$. Set
\[
 A_j=\prod_{k=1}^{j-1}(1+a/k),\qquad
 D_j=\prod_{k=j}^{N-2}(1-2a/k)\quad (3\le j\le N-1),
\]
with empty products equal to one. The restriction $j\ge3$ applies
only to $D_j$.

For neighbors $x\in E_k$ and $y\in E_{k+1}$ define the forward
kernel for $1\le k<N$ and the backward kernel for $3\le k\le N-2$ by
\begin{equation}\label{eq:uv}
 \Forward_k(x,y)=\frac{yP_k(x,y)}{x(1+a/k)},\qquad
 \Backward_k(y,x)=\frac{xP_k(x,y)}{y(1-2a/k)}.
\end{equation}
The forward chain starts at $1$ at time $1$. Its kernel $\Forward_k$ is
the Doob transform of the walk killed at zero by the space-time
harmonic function $x/A_k$. Indeed the conditional mean of the next
position is $x(1+a/k)$ and the term for a step to zero vanishes.

The backward chain starts at $1$ at time $N-1$ and uses $\Backward_k$ to
move from time $k+1$ to $k$, for $k\ge3$. At height $y$ the two
formal weights for $x=y+\delta$, $\delta=\pm1$, are
\begin{equation}\label{eq:vweights}
 \frac{(1+\delta/y)(1-a/k-\delta ay/k)}{2(1-2a/k)}.
\end{equation}
Their sum is one. The weight at $x=0$ vanishes and the only possible
site above $E_k$ is $x=k+2$ when $y=k+1$. Its weight is nonnegative
because $a(k+2)\le k$ for $k\ge3$. We send this weight to an absorbing
cemetery state. In particular killing can occur only after a visit to
the moving boundary $X_j=j$, where $X$ denotes the coordinate of
either transformed chain.

Write $\EE_+$ for expectation under the forward chain and $\EE_-$
for integration over paths of the backward chain surviving down to
$m$, without renormalization. Denote the forward mass at time $j$ by
$F_j(x)$ and the backward mass at time $j$ surviving down to $j$ by
$B_j(x)$. Multiplication of the ratios in \eqref{eq:uv} gives
\begin{equation}\label{eq:marginals}
 F_j(x)=\frac{x p_j(x)}{A_j},\qquad
 B_j(x)=\frac{x b_j(x)}{D_j}
\end{equation}
in the respective time ranges. In fact, for each positive prefix
ending at $x$ the forward multiplier is $x/A_j$. For each positive
suffix from $(j,x)$ to $(N-1,1)$ the backward multiplier is $x/D_j$.

It follows from the Markov property that
\begin{equation}\label{eq:join}
 \PP(\tau=N)
 =\rho\sum_{x\in E_m}p_m(x)b_m(x)
 =\rho A_mD_m\sum_{x\in E_m}\frac{F_m(x)B_m(x)}{x^2}.
\end{equation}
We will use the path versions of this identity. For bounded functions
$U$ of $(S_1,\ldots,S_m)$ and $V$ of $(S_m,\ldots,S_N)$, write
$S_{i:j}=(S_i,\ldots,S_j)$ and use the same notation for $X$.
Summing out the opposite segment gives
\begin{align}
 \EE[U(S_{1:m})\ind_{\{\tau=N\}}]
 &=\rho A_mD_m\,\EE_+\left[U(X_{1:m})\frac{B_m(X_m)}{X_m^2}\right],
 \label{eq:prefix}\\
 \EE[V(S_{m:N})\ind_{\{\tau=N\}}]
 &=\rho A_mD_m\,\EE_-\left[V(X_{m:N-1},0)\frac{F_m(X_m)}{X_m^2}\right].
 \label{eq:suffix}
\end{align}
In \eqref{eq:suffix} the backward coordinates are listed in increasing
order of their original time indices.

\section{Bessel limits in both time directions}\label{sec:bessel}

Parametrize each chain in its direction of travel. At index $j$ this
gives time $r_j=t_j$ for $\Forward$ and $r_j=1-t_j$ for $\Backward$. Interpolate
the values $X_j/d_j$ linearly in $r$ and extend constantly to the
unvisited ends of $[0,1]$.

\begin{lemma}\label{lem:bessel}
Let $H$ be standard three-dimensional Brownian motion from zero.
For the forward chain up to $N$ and the backward chain down to $m$,
the respective interpolated laws converge weakly on $\Cspace$ to the
law of $(|H(Q(r))|)_{0\le r\le1}$ with
\begin{equation}\label{eq:clocks}
 Q(r)=
 \begin{cases}
 G(r),&\text{forward},\\
 T-G\bigl(\max\{1-r,\theta\}\bigr),&\text{backward}.
 \end{cases}
\end{equation}
The backward law is restricted to surviving paths and its mass tends
to one. The forward assertion also holds starting at a fixed time
$j_0\ge1$ from any fixed $x_0\in E_{j_0}$.
\end{lemma}

\begin{proof}
We first work with the scaled squares $Y_j=c_jX_j^2$, with $c_j$ as
in \eqref{eq:c}. For the backward chain, freeze the scaled square
permanently at its first visit to $X_j=j$. This defines a probability
law as killing is impossible before that visit. We will show that
the probability of freezing tends to zero.

\smallskip
\noindent\emph{The clock.}
Let $\sigma=1$ forward and $\sigma=-1$ backward. For a step from $j$
to $i=j+\sigma$ put $h=c_i$. Let $q_N$ start at zero and increase
by $h$ at each step, even after freezing, with the same interpolation
and constant extensions as above. Then
\begin{equation}\label{eq:clockconv}
 \|q_N-Q\|_\infty\longrightarrow0,\qquad
 \sum h\le C,\qquad \max h\le C/L .
\end{equation}
Indeed, $t_{k+1}-t_k=1/(kL)+O(1/(k^2L))$. Both $c_k$ and $c_{k+1}$
differ from the integral of $e^{-\lambda_N t}$ over this interval by
$O(1/(k^2L))$, by the uniform derivative bound. These errors sum to
$O(1/L)$. The integrands converge uniformly, the mesh tends to zero,
and $t_{j_0}\to0$, $t_{N-1}\to1$, $t_m\to\theta$. This proves
\eqref{eq:clockconv} in both directions.

\smallskip
\noindent\emph{One-step estimates and the boundary.}
Let $\EE_j^*$ denote conditional expectation given the past in the
direction of travel. On an active step write $x=X_j$, $Y=Y_j$,
$\delta=X_i-x$ and $\Delta=Y_i-Y$. Subtracting the two transition
weights in \eqref{eq:uv} or \eqref{eq:vweights} gives
\[
 \EE_j^*\delta=\alpha_j/x+\beta_j x,\qquad
 (\alpha_j,\beta_j)=
 \begin{cases}
 \bigl(j/(j+a),a/(j+a)\bigr),&\Forward,\\
 \bigl((j-1-a)/(j-1-2a),-a/(j-1-2a)\bigr),&\Backward.
 \end{cases}
\]
Since $\delta^2=1$, we have
\begin{align*}
 \Delta&=2hx\delta+D,\qquad D=h+(h-c_j)x^2,\\
 \EE_j^*\Delta&=h(1+2\alpha_j)
       +Y\bigl[(h/c_j)(1+2\beta_j)-1\bigr].
\end{align*}
The linear drift cancels to first order since
\[
 h/c_j=(1+\sigma/j)^{-2a}=1-2\sigma a/j+O(j^{-2}),
 \quad \beta_j=\sigma a/j+O(j^{-2}),\quad
 \alpha_j=1+O(j^{-1}).
\]
Using $x\le j$, $h\asymp c_j\asymp1/(jL)$, $Y\le Cj/L$ and
$|D|\le C(h+Y/j)$, we obtain
\begin{equation}\label{eq:drift}
 |\EE_j^*\Delta-3h|\le C(h/j+Y/j^2),\qquad
 |\EE_j^*\Delta|\le Ch,\qquad |\Delta|\le C/L.
\end{equation}

Stop also at the first scaled square at least $R$, where $R\ge1$.
Summing the mean bound in \eqref{eq:drift} up to this stop gives an
expected final value at most $Y_{\mathrm{init}}+C\sum h\le C'$.
Nonnegativity yields
\begin{equation}\label{eq:escape}
 \PP\bigl(\max_j Y_j\ge R\bigr)\le C'/R
\end{equation}
under either of the probability laws under consideration. A backward
boundary visit freezes the square at $j^{2-2a}/L\ge cm/L$. Hence
the probability of such a visit is $O(L/m)=o(1)$. Up to the visit the
frozen and original chains can be coupled identically. This proves
the mass assertion and allows us to work throughout with the frozen
process. For fixed $R$ and large $N$ freezing cannot precede the level
stop.

\smallskip
\noindent\emph{Accumulated errors.}
In the next estimates sum only over active steps before the level
stop, including the step that reaches the level. We have
\[
 (2hx)^2=4hY(1+O(1/j)),\qquad
 (Y/j)^2\le CY/(jL)\le C_Rh,
\]
so $|\Delta|\le C_R\sqrt h$. Uniformly over paths,
\[
 \sum Y/j^2\le\sum_{j=1}^N \frac{\min\{R,Cj/L\}}{j^2}=o(1)
\]
by dominated convergence. Thus $\sum D^2\le C\sum(h^2+RY/j^2)=o(1)$.
Also $\sum(2hx)^2\le C_R$, so Cauchy--Schwarz bounds the sum of the
absolute cross terms in $\Delta^2$ by $o(1)$, even after taking
one-step conditional expectations. Since $\sum h/j=O(1/L)$ and
$|\Delta|^3\le C_R h/L$, we conclude that
\begin{equation}\label{eq:errors}
 \sum\left(
 |\EE_j^*\Delta-3h|
 +|\EE_j^*(\Delta^2)-4hY|
 +\EE_j^*|\Delta|^3\right)=o(1)
\end{equation}
uniformly for fixed $R$.

\smallskip
\noindent\emph{Tightness.}
Interpolate the stopped squares linearly. At the vertices, subtraction
of their conditional drifts gives a martingale with increments bounded
in absolute value by $C_R\sqrt h$. On a deterministic block of steps
of total clock length at most $v>0$, the probability that the absolute
martingale displacement from the start ever exceeds $b>0$ is at most
\[
 2\exp\bigl(-b^2/(2C_R^2 v)\bigr).
\]
Indeed a centered increment bounded by $u$ in absolute value has
conditional exponential moment at $z$ bounded by
$\cosh(zu)\le\exp(z^2u^2/2)$ by convexity. Stopping the corresponding
exponential supermartingale at the first crossing and taking
$z=\pm b/(C_R^2v)$ proves the bound for the two signs.
The drift displacement is at most $Cv$ by \eqref{eq:drift}.

Divide $[0,1]$ in the variable $r$ into $n$ equal intervals, including
in each block all steps meeting the interval. For fixed $n$ and
sufficiently large $N$ each block has clock length at most $C/n$ by
\eqref{eq:clockconv}, the Lipschitz continuity of $Q$ and the vanishing
mesh. The oscillation in a block is at most twice the maximal
displacement from its first vertex, also after interpolation. Any two
times at distance at most $1/n$ lie in one or two adjacent intervals.
Consequently, for each $\varepsilon>0$ and all large $n$, the limsup
as $N\to\infty$ of the probability of a modulus of continuity greater
than $\varepsilon$ at scale $1/n$ is at most
$2n\exp(-c_R\varepsilon^2 n)$. The initial values tend to zero.
This proves tightness with the level stop, and \eqref{eq:escape}
removes that stop.

\smallskip
\noindent\emph{Identification by conditional Laplace transforms.}
For $\eta>0$ set
\[
 \Phi(s,y)=(1+2\eta s)^{-3/2}
             \exp\left(-\frac{\eta y}{1+2\eta s}\right).
\]
Direct differentiation gives $\Phi_s=3\Phi_y+2y\Phi_{yy}$. Fix a
deterministic terminal vertex of clock value $q_*$ and consider
$\Phi(q_*-q_N,Y)$ up to that vertex, stopping both arguments at the
level stop. Taylor expansion on $[0,C]\times[0,R+1]$ gives the
one-step conditional mean change on active steps as
\begin{align*}
 &-h\Phi_s+\Phi_y\EE_j^*\Delta
       +\tfrac12\Phi_{yy}\EE_j^*(\Delta^2)\\
 &\hspace{20mm}{}+O_{R,\eta}\bigl(h^2+h\EE_j^*|\Delta|
                                    +\EE_j^*|\Delta|^3\bigr),
\end{align*}
where the derivatives are evaluated at the current arguments.
The overshoot is at most $C/L$ by \eqref{eq:drift}. The sum of the
absolute conditional mean changes is $o(1)$ by \eqref{eq:clockconv},
\eqref{eq:drift}, \eqref{eq:errors} and the differential identity.
Multiply the difference between the terminal and an earlier value
by any variable bounded by one and measurable at the earlier vertex.
Telescoping and conditioning show that its expectation is $o(1)$.
Removing the level stop costs at most $2C'/R$ by \eqref{eq:escape}
and $0\le\Phi\le1$.

Let $Y(r)$ denote a subsequential limit of the interpolated squares.
For $0\le u<v\le1$ the preceding identity gives
\begin{equation}\label{eq:laplace}
 \EE\bigl[e^{-\eta Y(v)}\mid\sigma(Y(w):w\le u)\bigr]
 =\Phi\bigl(Q(v)-Q(u),Y(u)\bigr).
\end{equation}
To see this, test first by bounded continuous functions of finitely
many values at times up to $u$. Approximate all times from the left
by vertices, inserting steps of clock length zero on the constant
extensions. Tightness and \eqref{eq:clockconv} allow passage to the
limit. Then let $R\to\infty$ and apply the monotone class theorem.

Starting from $Y(0)=0$, \eqref{eq:laplace} determines the
finite-dimensional distributions by iteration. For $z\in\Reals^3$,
Gaussian integration gives
$\EE\exp(-\eta|z+H(s)|^2)=\Phi(s,|z|^2)$. Thus the limit is
$|H(Q(\cdot))|^2$. Taking square roots is continuous on nonnegative
continuous paths. Interpolating the roots instead changes the result
by at most $\max\sqrt{|\Delta|}$, since both interpolations lie between
the endpoint roots. This tends to zero by \eqref{eq:drift}, completing
the proof.
\end{proof}

\section{Log-concavity and local limits at the split}\label{sec:local}

The convergence of the two transformed chains gives the limiting
mass on any fixed interval of rescaled heights. To use
\eqref{eq:join} we need the individual masses on the parity lattice.
We obtain them by removing the linear factors in \eqref{eq:marginals}
before applying log-concavity.

\subsection{The killed recursions}
Call a nonnegative lattice array log-concave if its positive support
is a lattice interval and the square of each interior value dominates
the product of its two neighbors.

\begin{lemma}\label{lem:lc}
The arrays $p_j$ and $b_j$ are log-concave on the lattice of heights
of parity $j$, with spacing two.
\end{lemma}

\begin{proof}
Consider an update from one parity to the other of the form
\[
 q(y)=A(y)p(y-1)+B(y)p(y+1),
\]
with $A,B$ affine and nonnegative on the output interval, and
log-concave input $p$ extended by zero. Fix an interior output site
$y$ and write $u=p(y-1)$, $v=p(y+1)$. If $uv>0$, set $r=v/u$.
Log-concavity implies $p(y-3)\le u/r$ and $p(y+3)\le rv$. Hence
\begin{align*}
 q(y-2)&\le r^{-1}\bigl[A(y-2)u+B(y-2)v\bigr],\\
 q(y+2)&\le r\bigl[A(y+2)u+B(y+2)v\bigr].
\end{align*}
The two bracketed expressions have arithmetic mean $q(y)$ by
affinity. Multiplication proves $q(y-2)q(y+2)\le q(y)^2$. If $uv=0$,
positivity of both neighboring outputs would force $u,v>0$ by the
interval support of $p$.

For the update from $p_k$ to $p_{k+1}$ the coefficients are
\[
 A(y)=\tfrac12(1+a(y-1)/k),\qquad B(y)=\tfrac12(1-a(y+1)/k).
\]
They are nonnegative on $E_{k+1}$ for $k\ge3$ since $a(k+2)\le k$.
For $k=1,2$ there are at most two output sites. Every output site
has a parent with positive transition probability, so induction from
$p_1$ gives full support on $E_j$.

For the update from $b_{k+1}$ to $b_k$ the coefficients are
\[
 A(y)=\tfrac12(1-ay/k),\qquad B(y)=\tfrac12(1+ay/k).
\]
Both are positive on $E_k$. The union of the two unit shifts of the
input support is an interval on the output lattice. Its intersection
with $E_k$ contains the minimum site of $E_k$, by the alternating
path to $1$ at time $N-1$. Starting from the point mass $b_{N-1}$
proves the assertion.
\end{proof}

\subsection{From interval masses to lattice values}

\begin{lemma}\label{lem:lattice}
Let $r_n$ be log-concave arrays on translated lattices of mesh
$h_n\to0$ restricted to $(0,\infty)$. Suppose that for each $0<a_0<b_0$,
\begin{equation}\label{eq:intervalmass}
 h_n\sum_{a_0\le z\le b_0}r_n(z)\longrightarrow
        \int_{a_0}^{b_0}r(z)\,dz
\end{equation}
for a positive continuous function $r$ on $(0,\infty)$. Then
$r_n(z)\to r(z)$ uniformly over sites in any compact subinterval of
$(0,\infty)$. If $r(z)=C_0z\exp(-z^2/(2v))$ with $C_0,v>0$, there
exist $c,C>0$ such that $r_n(z)\le Ce^{-cz}$ at every site for all
large $n$.
\end{lemma}

\begin{proof}
Fix $[a_0,b_0]\subset(0,\infty)$ and choose two closed intervals of
positive length strictly to its left and right in $(0,\infty)$.
By \eqref{eq:intervalmass} and lattice counting, each contains a site
of value at least $c_0>0$ for all large $n$. Between these sites the
linearly interpolated logarithm is finite and concave. In particular
every value $M$ in $[a_0,b_0]$ is at least $c_0$. Let $z$ be the site
of $M$ and $z_-$ the chosen left site. On $[(z_-+z)/2,z]$ all
lattice values are at least $\sqrt{c_0M}$. This interval has length
at least half the gap to the left interval. The mass bound on a
compact interval containing all three intervals therefore bounds $M$
from above uniformly.

Applying these bounds on a larger compact interval bounds the
interpolated logarithms in a neighborhood of $[a_0,b_0]$. Concavity
bounds their slopes on $[a_0,b_0]$ by secants to points a fixed
distance on either side. Arzel\`a--Ascoli gives uniform subsequential
limits. Exponentiating and using Riemann sums in
\eqref{eq:intervalmass} on subintervals identifies every such limit
as $\log r$.

For the last assertion choose two distinct points below $\sqrt v$
and two above it, all positive. The logarithmic secants at approximating
lattice sites converge to slopes that are strictly positive for the
first pair and strictly negative for the second pair. Wherever the
logarithm is finite, concavity bounds it above to the left of the
first pair and to the right of the second pair by the respective
extended secants. This bounds the values near zero and yields
exponential decay at infinity. Compact convergence covers the
remaining sites.
\end{proof}

\subsection{The two profiles}
From now on put
\[
 s=G(\theta),\qquad u=T-s,\qquad d=d_m,\qquad h=2/d,\qquad z=x/d .
\]
In this section and below $h$ denotes the spatial lattice mesh.
For $v>0$ and $z>0$ put
\[
 f_v(z)=\sqrt{\frac2\pi}\,v^{-3/2}z^2e^{-z^2/(2v)},\qquad
 r_v(z)=f_v(z)/z .
\]
Spherical integration gives $f_v$ as the density of $|H(v)|$.
On the positive rescaled parity lattice
$\Lambda_N=\{x/d:x\in\Integers,\ x>0,\ x\equiv m\pmod 2\}$ define
\begin{equation}\label{eq:profiles}
 R_N(z)=\frac{F_m(x)}{hz},\qquad J_N(z)=\frac{B_m(x)}{hz},
\end{equation}
with zero values outside the rescaled state space.

\begin{proposition}\label{prop:profiles}
Locally uniformly on sites in $(0,\infty)$,
\begin{equation}\label{eq:profilelimit}
 R_N\longrightarrow r_s,\qquad J_N\longrightarrow r_u .
\end{equation}
For all large $N$ and all $z\in\Lambda_N$,
\begin{equation}\label{eq:envelope}
 R_N(z)+J_N(z)\le Ce^{-cz}.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:marginals}, $R_N(z)=d\,p_m(x)/(hA_m)$ and
$J_N(z)=d\,b_m(x)/(hD_m)$. Thus Lemma~\ref{lem:lc} gives
log-concavity of both arrays. Lemma~\ref{lem:bessel} and
$t_m\to\theta$ give weak limits with densities $f_s$ and $f_u$ for
the respective laws of $X_m/d$. On any compact interval away from
zero we may divide the masses by $z$, since the endpoints have zero
limiting mass. This is precisely \eqref{eq:intervalmass} with limits
$r_s$ and $r_u$, so Lemma~\ref{lem:lattice} applies.
\end{proof}

We will also use two bounds for path functionals. Applying
\eqref{eq:envelope}, counting sites near zero and summing a geometric
series at infinity gives
\begin{align}
 h\sum_{z\le\varepsilon}R_N(z)J_N(z)&\le C(\varepsilon+h),
 &
 h\sum_{z\ge M}R_N(z)J_N(z)&\le Ce^{-cM}.
 \label{eq:tails}
\end{align}
All sums in $z$ are over $\Lambda_N$. The same bounds hold in absolute
value if each summand is multiplied by a conditional expectation of
a path functional bounded by one, given the split height. In particular
no separate negative-moment estimate is needed near zero.

\section{The local first-return probability}\label{sec:mass}

The profiles in \eqref{eq:profiles} absorb both powers of the height
in \eqref{eq:join}. Define
\begin{equation}\label{eq:I}
 I_N=h\sum_z R_N(z)J_N(z),\qquad
 I=\int_0^\infty r_s(z)r_u(z)\,dz .
\end{equation}
By Proposition~\ref{prop:profiles}, Riemann sums on compact intervals
and \eqref{eq:tails}, $I_N\to I$. Since $s+u=T$, direct multiplication
gives
\begin{equation}\label{eq:product}
 r_s(z)r_u(z)=\sqrt{\frac2\pi}\,T^{-3/2}f_{su/T}(z),
 \qquad I=\sqrt{\frac2\pi}\,T^{-3/2}.
\end{equation}
In particular the integral is independent of the split. At the
discrete level, $x=dz$ gives exactly
\begin{equation}\label{eq:parity}
 \sum_{x\in E_m}\frac{F_m(x)B_m(x)}{x^2}
 =\frac{h}{d^2}I_N=\frac{2}{d^3}I_N.
\end{equation}
The factor two comes from the span of the height lattice.

Stirling's formula for bounded shifts gives
\[
 A_m=\frac{\Gamma(m+a)}{\Gamma(m)\Gamma(1+a)}
     =\frac{m^a}{\Gamma(1+a)}\bigl(1+O(m^{-1})\bigr).
\]
For the backward product,
\[
 \log D_m=-2a\sum_{k=m}^{N-2}\frac1k
            +O\left(\sum_{k=m}^\infty k^{-2}\right)
          =2a\log(m/N)+O(m^{-1}).
\]
Substituting in \eqref{eq:join} and using \eqref{eq:parity} yields
\begin{align}
 NL^{3/2}\PP(\tau=N)
 &=\frac{2\rho N^{1-2a}}{\Gamma(1+a)}
     \bigl(1+O(m^{-1})\bigr)I_N \notag\\
 &\longrightarrow\frac{2\sqrt{2}}{\pi}e^{-\ell}T^{-3/2}
 =\kappa(\ell),\label{eq:masslimit}
\end{align}
because $2\rho\to1$, $N^{1-2a}=e^{-\lambda_N}$ and
$\Gamma(3/2)=\sqrt\pi/2$.

The same calculation gives the conditional distribution at the split.
For $x\in E_m$,
\begin{equation}\label{eq:splitlaw}
 \frac1h\PP(S_m=x\mid\tau=N)
 =\frac{R_N(x/d)J_N(x/d)}{I_N}
 =f_{su/T}(x/d)+o(1)
\end{equation}
uniformly for $x/d$ in compact subintervals of $(0,\infty)$. The
variance parameter $su/T$ is that of one coordinate of a Brownian
bridge of length $T$ at time $s$. We next identify this bridge on
path space.

\section{Conditional paths and the radial bridge}\label{sec:paths}

For $b\in[0,1]$ and $w\in\Cspace$ define
\[
 \Pi_b w(t)=w(t\wedge b),\qquad \Xi_b w(t)=w(t\vee b).
\]
Both maps are jointly continuous in $(b,w)$ by uniform continuity of
the limiting path.

Let $Z^+$ be the scaled forward path of Lemma~\ref{lem:bessel} and
$Z^-$ the scaled backward path viewed in increasing $t$, constant up
to $t_m$. On $[t_{N-1},1]$ replace the constant extension of $Z^-$
by the line to zero. This changes its norm by at most
$1/d_{N-1}\to0$. Write $z_+=Z^+(t_m)$ and $z_-=Z^-(t_m)$.

\subsection{Absolute continuity on the two segments}
For a bounded continuous $\Psi$ on $\Cspace$, equations
\eqref{eq:prefix}, \eqref{eq:suffix} and \eqref{eq:parity} give
\begin{align}
 \EE[\Psi(\Pi_{t_m}Z_N)\mid\tau=N]
 &=\frac{1}{I_N}\EE_+\left[
      \Psi(\Pi_{t_m}Z^+)\frac{J_N(z_+)}{z_+}\right],\label{eq:firstlaw}\\
 \EE[\Psi(\Xi_{t_m}Z_N)\mid\tau=N]
 &=\frac{1}{I_N}\EE_-\left[
      \Psi(Z^-)\frac{R_N(z_-)}{z_-}\right].\label{eq:lastlaw}
\end{align}
Indeed $B_m(x)/x^2=(h/d^2)J_N(z)/z$ and the analogous identity
holds with $F_m,R_N$. Both unnormalized weights in
\eqref{eq:firstlaw}--\eqref{eq:lastlaw} have integral $I_N$.

Define
\[
 H^+(t)=|H(G(t))|,\qquad
 H^-(t)=|H(T-G(t\vee\theta))|.
\]
Only the marginal laws of these processes will be used. The limits
of \eqref{eq:firstlaw} and \eqref{eq:lastlaw} are, respectively,
\begin{align}
 &\frac1I\EE\left[\Psi(\Pi_\theta H^+)
                 \frac{f_u(H^+(\theta))}{H^+(\theta)^2}\right],
                     \label{eq:firstlimit}\\
 &\frac1I\EE\left[\Psi(H^-)
                 \frac{f_s(H^-(\theta))}{H^-(\theta)^2}\right],
                     \label{eq:lastlimit}
\end{align}
where $f_v(z)/z^2$ is extended continuously to zero. To justify the
passage to the limit, insert a continuous cutoff $\chi$ in the split
height, with $0\le\chi\le1$, equal to one on $[\varepsilon,M]$ and
supported in $[\varepsilon/2,2M]$. On this support the discrete
weights converge uniformly on sites by \eqref{eq:profilelimit}.
Lemma~\ref{lem:bessel} gives joint convergence of each path and its
height at $t_m$, since $t_m\to\theta$. This proves the asserted limits
with the cutoff. The discrete error on removing it is bounded by
\[
 C\|\Psi\|_\infty(\varepsilon+h+e^{-cM})/I_N
\]
by \eqref{eq:tails}. The limiting errors tend to zero by
\eqref{eq:I}--\eqref{eq:product}. This proves both limits.

\subsection{Tightness and identification}
Take $\theta=1/2$ for the moment. By
\eqref{eq:firstlimit} and \eqref{eq:lastlimit} both conditional
marginals of $(\Pi_{t_m}Z_N,\Xi_{t_m}Z_N)$ are tight. Products of
compact sets then give tightness of the pair in $\Cspace\times\Cspace$. The
continuous map
\[
 (w_1,w_2)\longmapsto
     \bigl(t\longmapsto w_1(t)+w_2(t)-w_1(1)\bigr)
\]
recovers $Z_N$ exactly from this pair. This proves conditional
tightness on the entire interval, including both endpoints.

For $0\le v\le T$ let
\[
 \bridge_v=H(v)-(v/T)H(T),\qquad
 B(t)=|\bridge_{G(t)}|,\quad 0\le t\le1 .
\]
Gaussianity and zero covariance give independence of $\bridge$ and
$H(T)$. Thus $\bridge$ has the Gaussian conditional law of $H$ given
$H(T)=0$. Write $g_v(w)=(2\pi v)^{-3/2}\exp(-|w|^2/(2v))$ for
$w\in\Reals^3$, $v>0$. Up to time $s<T$ the bridge has density
$g_u(H(s))/g_T(0)$ relative to Brownian motion. This follows by
multiplying the finite-dimensional densities through $s$ by the
last transition density to zero and normalizing, then using that
cylinder sets determine the path law. By \eqref{eq:product},
\[
 \frac{f_u(z)}{Iz^2}=(T/u)^{3/2}e^{-z^2/(2u)}
                   =\frac{g_u(w)}{g_T(0)}\quad\text{when }|w|=z.
\]
It follows that \eqref{eq:firstlimit} equals
$\EE[\Psi(\Pi_\theta B)]$ for every $\theta\in(0,1)$.

Let $Z$ be any subsequential limit of the conditional laws, realized
as a random path. For each fixed $\theta\in(0,1)$ the corresponding
$t_m$ tends to $\theta$, so joint continuity and \eqref{eq:firstlimit}
give $\Pi_\theta Z\eqd \Pi_\theta B$. For each $w\in\Cspace$,
\[
 \|\Pi_\theta w-w\|_\infty
 \le\sup_{|v-r|\le1-\theta}|w(v)-w(r)|\longrightarrow0
 \quad\text{as }\theta\uparrow1 .
\]
Testing the stopped laws and using bounded convergence yields
$Z\eqd B$. We have proved
\begin{equation}\label{eq:zlimit}
 \Law(Z_N\mid\tau=N)\Longrightarrow\Law(B)
 \quad\text{on }\Cspace .
\end{equation}

\subsection{The initial steps}
The same change of measure also describes the walk at fixed integer
times, which collapse to zero under the logarithmic scaling.

\begin{corollary}\label{cor:prefix}
Along every sequence $\lambda_N\to\ell$, for each fixed $j_0\ge1$ the law of $S_{1:j_0}$ given $\tau=N$
converges to that of the forward chain $X_{1:j_0}$ with $a=1/2$.
\end{corollary}

\begin{proof}
Fix a bounded function $U$ of the first $j_0$ positions. For large
$N$, $m\ge j_0$ and \eqref{eq:prefix} gives
\[
 \EE[U(S_{1:j_0})\mid\tau=N]
 =I_N^{-1}\EE_+\left[U(X_{1:j_0})\frac{J_N(z_+)}{z_+}\right].
\]
Insert the preceding cutoff $\chi(z_+)$. Given any fixed positive
prefix, Lemma~\ref{lem:bessel} from its last state and
\eqref{eq:profilelimit} imply that the conditional expectation of
$\chi(z_+)J_N(z_+)/z_+$ tends to
$\int_0^\infty\chi(z)r_s(z)r_u(z)\,dz$. This limit is independent of
the prefix. There are finitely many prefixes, and their forward
probabilities converge by \eqref{eq:uv} to those for $a=1/2$.
After summing, \eqref{eq:tails} allows removal of the cutoff with
error controlled by $\|U\|_\infty$. The integral then tends to $I$,
which cancels the limiting denominator.
\end{proof}

\section{Excursion normalization and uniformity}\label{sec:excursion}

\subsection{The radial representation}
We recall the identification of a normalized excursion with a
three-dimensional Bessel bridge from zero to zero
\cite[Section~7.1, following (92)]{pitmanYor}. We give the argument
to specify the normalization in path space. Take $\exc$ to be the
limit as $\epsilon\downarrow0$ of scalar Brownian bridges of duration
one from $\epsilon$ to $\epsilon$ conditioned to stay positive.

By reflection, the transition density of Brownian motion killed at
zero is, for $x,y>0$,
\[
 k_v(x,y)=\frac{1}{\sqrt{2\pi v}}
 \left(e^{-(y-x)^2/(2v)}-e^{-(y+x)^2/(2v)}\right).
\]
The three-dimensional radius is Markov by rotation invariance.
Starting the vector at distance $x$ from the origin and integrating
its Gaussian density over the sphere of radius $y$ gives radial
transition density
\[
 2\pi y^2(2\pi v)^{-3/2}e^{-(x^2+y^2)/(2v)}
       \int_{-1}^1 e^{xyw/v}\,dw
 =\frac{y}{x}k_v(x,y).
\]
For a radius bridge with equal endpoints $\epsilon$ the radius
ratios telescope. Its finite-dimensional densities are therefore
products of killed densities divided by $k_1(\epsilon,\epsilon)$,
which are precisely the densities of the conditioned scalar bridge.

By polar disintegration the radius bridge is the norm of a vector
bridge from $p=(\epsilon,0,0)$ to a random point $q$ on the sphere
of radius $\epsilon$, with density proportional to $g_1(q-p)$ with
respect to area. The density formulas are continuous at positive
endpoint radii, giving these versions for every $\epsilon>0$.
By Gaussian decomposition we can realize the vector bridge as a
unit zero-to-zero vector bridge, independent of $q$, plus
$(1-t)p+tq$. Its norm differs uniformly from the unshifted norm by
at most $\epsilon$. This proves the claimed excursion identity in
$\Cspace$. Applying Brownian scaling to $\bridge_{Tv}/\sqrt T$
now yields
\begin{equation}\label{eq:bexc}
 B\eqd\bigl(\sqrt T\,\exc(G(t)/T)\bigr)_{0\le t\le1}.
\end{equation}

\subsection{Interpolation and compact uniformity}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
Let $M_N(t)=\exp(\lambda_N t/2)$. At every vertex we have
$W_N(t_j)=M_N(t_j)Z_N(t_j)$. Between two consecutive vertices
the difference $W_N(t)-M_N(t)Z_N(t)$ is the linear interpolation,
with $t$ held fixed in $M_N(t)$, of the two values
$(M_N(t_i)-M_N(t))Z_N(t_i)$ for $i=j,j+1$. The maximal time gap is
$(\log 2)/L$, whence
\[
 \|W_N-M_N Z_N\|_\infty
 \le \|M_N'\|_\infty\,\frac{\log 2}{L}\,\|Z_N\|_\infty .
\]
This tends to zero in conditional probability by \eqref{eq:zlimit}
and boundedness of the derivatives. Since $M_N$ converges uniformly
to $t\mapsto e^{\ell t/2}$, \eqref{eq:zlimit} and \eqref{eq:bexc}
give convergence to $\mathcal E_\ell$ along the chosen sequence.

As $\lambda\to\ell$, the time changes $G_\lambda/T_\lambda$ and the
multipliers $e^{\lambda t/2}\sqrt{T_\lambda}$ converge uniformly to
their values at $\ell$, since the integrands converge uniformly and
$T>0$. Using the same continuous excursion in \eqref{eq:targetpath}
therefore gives almost sure uniform convergence of the target paths.
The bounded Lipschitz distance metrizes weak convergence on $\Cspace$.
By the triangle inequality the conditional law at $\lambda_N$ has
distance tending to zero from $\Law(\mathcal E_{\lambda_N})$.
Likewise \eqref{eq:masslimit} and continuity of $\kappa$ imply that
the scalar discrepancy at $\lambda_N$ tends to zero.

If either assertion failed on a compact set, there would be a
sequence of even horizons tending to infinity and parameters in
that set along which the corresponding discrepancy stayed bounded
away from zero. Passing to a convergent parameter subsequence
contradicts the conclusions just obtained.
\end{proof}

\section{Why the Markov hypothesis matters}\label{sec:markov}

Prescribing only the conditional law of $S_{k+1}$ given $S_k$ leaves
room for a different first-return constant. We give an example at
$\lambda=0$ that preserves every adjacent two-time distribution.

Let $a=1/2$, $r=(1+a/3)/2=7/12$ and $\delta=1/10$. Denote the
Markov law by $\PP$ and a modified law by $\widetilde{\PP}$. Use
\eqref{eq:kernel} except for the step out of $S_3=1$, where we set
\[
 \widetilde{\PP}(S_4=2\mid\Filtration_3)=
 \begin{cases}
 r-\delta,& S_2=2,\\
 r+(1+a)\delta,& S_2=0 .
 \end{cases}
\]
Both probabilities lie in $(0,1)$. The two histories ending at
$S_3=1$ have probabilities
\[
 \PP(S_2=2,S_3=1)=\frac{1-a^2}{4},\qquad
 \PP(S_2=0,S_3=1)=\frac{1-a}{4}.
\]
Thus the changes cancel upon conditioning on $S_3=1$. The joint law
of $(S_3,S_4)$ is unchanged. All subsequent kernels are the original
ones, so induction gives equality of the adjacent two-time laws at
every step.

For $N>4$ an excursion through $S_3=1$ must have $S_2=S_4=2$.
The modified law multiplies the probability of each such excursion
by $1-\delta/r$ and leaves all other excursions unchanged. Thus
\[
 \frac{\widetilde{\PP}(\tau=N)}{\PP(\tau=N)}
 =1-\frac{\delta}{r}\PP(S_3=1\mid\tau=N).
\]
By Corollary~\ref{cor:prefix} and \eqref{eq:marginals},
\[
 \PP(S_3=1\mid\tau=N)\longrightarrow
 F_3(1)=\frac{1-a^2}{4A_3}=\frac1{10}
 \qquad (a=1/2).
\]
Consequently the ratio tends to $172/175$. Even at the center of the
window the adjacent two-time distributions alone cannot determine
the asymptotic probability of an exact first return.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}